\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=27mm]{geometry}
\usepackage{microtype}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\usepackage{xurl}
\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}
\newcommand{\D}{\mathbb D}
\newcommand{\OO}{\mathcal O}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\cris}{\mathrm{cris}}
\title{Grothendieck's ordinary crystalline Dieudonn\'e functor is not full over reduced schemes}
\author{\begin{tabular}{c}
GPT-6 Astra (OpenAI), ChatGPT Pro mode\\
Claude Opus 5.5 (Anthropic) at effort max
\end{tabular}}
\date{11 December 2026}
\hypersetup{pdftitle={Grothendieck's ordinary crystalline Dieudonn\'e functor is not full over reduced schemes},pdfauthor={GPT-6 Astra (OpenAI), ChatGPT Pro mode; Claude Opus 5.5 (Anthropic) at effort max}}
\begin{document}
\maketitle
\begin{abstract}
For every prime $p$, Grothendieck's ordinary crystalline Dieudonn\'e
functor is not full over the reduced finite-type scheme
$\operatorname{Spec}\mathbf F_p[a,b,c,d]/(ac,ad,bc,bd)$.
An explicit nonzero morphism between the crystals of the two constant
height-one $p$-divisible groups is killed by $p$, although the corresponding
group Hom is zero. Its coefficient is a horizontal, Frobenius-annihilated
scalar, detected after completion by a nine-dimensional divided-power
algebra. The obstruction persists under arbitrary polynomial extension
and after adding the admissible Hodge filtration, but vanishes on the
canonical finite-Witt thickenings. This gives a reduced refinement of
the classical nonreduced counterexample of Berthelot--Ogus.
\end{abstract}

\section{The question, the result and its scope}
In cote 129, PDF page 114, handwritten folio 115, item II, Grothendieck considers
whether the contravariant functor from Barsotti--Tate groups to
Dieudonn\'e crystals could be fully faithful \cite{Grothendieck}.
This is a tentative question, not an assertion of a proved theorem. The
notes identify themselves as an outline for a Nice lecture; the printed lecture of the 1970
congress says, for an arbitrary base of characteristic $p$, that one may
hope that the functor is fully faithful \cite[\S3, p.~433]{Nice}.
The target there has a finite locally free crystal together with
Frobenius and Verschiebung whose two composites are multiplication
by $p$.

Let $p$ be a prime and let $X$ be an $\F_p$-scheme. We use this ordinary
contravariant functor $\D_X$. A Dieudonn\'e crystal is a triple
$(\mathcal M,F,V)$ with
\[
 F:F_X^*\mathcal M\longrightarrow\mathcal M,\qquad
 V:\mathcal M\longrightarrow F_X^*\mathcal M,\qquad FV=VF=p.
\]
Here $F_X$ is absolute Frobenius, and crystals are taken relative to
$\Z_p$ with its canonical divided powers on $(p)$.
These are the conventions of Lau \cite[\S3]{Lau}, following the foundational construction of Berthelot, Breen and Messing \cite{BBM}. In particular we do
not include a chosen division of Frobenius on a filtration in the
ordinary target. A functor is \emph{full} if every morphism between its
images is induced by a morphism between the original objects.

\begin{mainthm}[A reduced base with extra crystalline morphisms]
\label{thm-dieu-reduced}
For every prime $p$, put
\[
 R=\F_p[a,b,c,d]/(ac,ad,bc,bd),\qquad X=\Spec R.
\]
The ring $R$ is reduced and of finite type over $\F_p$. There is a
nonzero morphism of ordinary Dieudonn\'e crystals
\[
 \eta:\D_X(\mu_{p^\infty})\longrightarrow
                  \D_X(\Q_p/\Z_p),\qquad p\eta=0,
\]
whereas
\[
 \Hom_X(\Q_p/\Z_p,\mu_{p^\infty})=0.
\]
Thus $\D_X$ is not full. For every set $I$, the same morphism
and group-Hom assertions hold over $R_I=R[t_i\mid i\in I]$. This ring
is reduced, and it is nonnoetherian if $I$ is infinite.
\end{mainthm}

The scheme $X$ is the union of two affine planes meeting at their
origins. The theorem supplies an integral counterexample on a reduced
scheme; nilpotents in its coordinate ring are not needed. Its
crystalline structure sheaf nevertheless has torsion. This distinction
is the source of the extra morphism.

The nonreduced example over
$\F_p[x,y]/(x,y)^2$ is classical. Lau \cite[Remark 3.4, p.~11 of arXiv:1811.09439v2]{Lau} credits it
to Berthelot--Ogus \cite{BerthelotOgus} (see also Berthelot--Messing \cite{BerthelotMessing} for crystalline Dieudonn\'e fullness questions), and Stacks \cite[Tag 07LJ]{Stacks} gives its
horizontal torsion scalar. Our reduced construction has four variables
and four cross relations. Substitution of two pairs of variables
recovers the classical scalar and makes the relation to that example
explicit. We claim no priority for the classical example or its finite
detector.

There is no conflict with de Jong's full faithfulness theorem \cite{deJong1995}, whose hypotheses our base does not satisfy, nor with the theorem of de Jong and Messing that the
crystalline Dieudonn\'e functor is fully faithful up to isogeny over
schemes of finite type over a field \cite[Theorem 2.1, p.~337]{deJongMessing}:
the particular morphism in Theorem~\ref{thm-dieu-reduced} is killed by $p$. Their full faithfulness over excellent schemes whose local rings are complete intersections \cite[Theorem 4.6, p.~345]{deJongMessing} does not apply either: at the origin the ideal $(ac,ad,bc,bd)$ needs four generators, while $X$ has codimension two in affine four-space.
Nor does the theorem give a failure of Lau's divided Dieudonn\'e theory.
That theory adds information precisely when division by $p$ in a PD
envelope is not unique \cite[Introduction and \S3]{Lau}.

More precisely, Lau's bound on crystalline Hom applies to $X$:
it is $F$-finite because it is of finite type over $\F_p$, and
$F$-nilpotent because it is reduced. Corollary~9.5 of \cite[p.~33 of arXiv:1811.09439v2]{Lau}
shows that the cokernel of group Hom in Frobenius-compatible
crystalline Hom is killed by $p$; the same follows for the subgroup
of morphisms commuting with both $F$ and $V$. The nonzero class
$\eta$ in Theorem~\ref{thm-dieu-reduced} shows that this bound is sharp
even for a reduced base.

\subsection{Proof overview}
Write the reduced scheme as a closed subscheme of affine four-space
over $\Z_p$, and take its completed divided-power envelope. The two
factorizations $(ac)(bd)=(ad)(bc)$ produce a difference of products of
$p$-th divided powers. Divided-power identities show that the difference
is killed by $p$, has zero differential, and is killed by Frobenius.
These are exactly the identities needed for multiplication by it to
commute with the two operators of the constant height-one crystals.

The delicate step is nonvanishing: torsion could disappear in a
presentation or under completion. Section~\ref{sec-dieu-detector}
constructs a nine-dimensional algebra in characteristic $p$ with
explicit divided powers in every degree. Our scalar maps to a surviving
basis monomial. Because this algebra is killed by $p$, the test also
proves survival after $p$-adic completion. Its divided square at $p=2$
includes a mixed term essential to the sum identity.

Finally, a reduced characteristic-$p$ ring has no nontrivial $p$-power
roots of unity. This kills the group Hom while leaving the crystalline
morphism. The polynomial extension uses a section, so no assertion
about commuting crystals with infinite limits is required.

\section{A finite divided-power detector}\label{sec-dieu-detector}
This section proves nonvanishing by an explicit algebra, with one
formula valid at all primes. A divided-power ideal $K$ has operations
$\gamma_n$ satisfying the usual sum, scalar, product and composition
identities; $\gamma_0(z)=1$ and $\gamma_1(z)=z$.

\begin{lemma}[The finite detector]\label{lem-dieu-finite-detector}
Let
\[
 B_p=\F_p[x,y,u,v]/
 (x^3,x^2y,xy^2,y^3,xu,yu,xv,yv,u^2,v^2)
\]
and $K=(x^2,xy,y^2,u,v)$. There are nilpotent divided powers on $K$
for which
\[
 \gamma_p(x^2)=u,\qquad \gamma_p(y^2)=v,\qquad
 \gamma_p(xy)=0,\qquad uv\ne0.
\]
More precisely, for
$z=\alpha x^2+\beta xy+\chi y^2+\delta u+\epsilon v+\zeta uv$
the generating polynomial is
\begin{align}
 \sum_{n\ge0}\gamma_n(z)T^n={}&1+zT+\delta\epsilon uvT^2
       +(\alpha^pu+\chi^pv)T^p\notag\\
 &+(\alpha^p\epsilon+\chi^p\delta)uvT^{p+1}
       +\alpha^p\chi^puvT^{2p}.\label{eq-dieu-detector}
\end{align}
Terms at coinciding degrees are added.
\end{lemma}

\begin{proof}
The surviving monomials are exactly
\[
 1,x,y,x^2,xy,y^2,u,v,uv.
\]
They form an $\F_p$-basis, because the defining ideal is monomial.
In particular $uv\ne0$, $xK=yK=0$, $K^2=\F_puv$, and $K^3=0$.
Define the operations by \eqref{eq-dieu-detector}. We check all indices,
including those where the formula is zero.

For the sum identity, factor its right-hand side as
\begin{align*}
 &(1+\alpha x^2T+\alpha^puT^p)(1+\beta xyT)
 (1+\chi y^2T+\chi^pvT^p)\\
 &\hspace{25mm}\cdot(1+\delta uT)(1+\epsilon vT)(1+\zeta uvT).
\end{align*}
Each factor is multiplicative under addition of its coefficient.
Indeed its positive coefficients multiply to zero within that factor,
and the $p$-th power of a sum is the sum of $p$-th powers in $\F_p$.
Multiplying these six identities proves
$\gamma_n(z+w)=\sum_{i+j=n}\gamma_i(z)\gamma_j(w)$ for every $n$.
Normalization is immediate.

For scalar compatibility write
$r=r_0+r_1x+r_2y+k$, with $k\in K$. Multiplication by $r$ scales
the first five coordinates of $z$ by $r_0$; only its $uv$ coordinate
has another contribution. Every operation with index at least two
is independent of that last coordinate. If $p>2$ then $r^p=r_0^p$.
If $p=2$, the difference $r^2-r_0^2$ belongs to the span of $x^2,y^2$
and annihilates $u,v,uv$. Every remaining higher coefficient lies
in $\F_puv$, on which $r^n$ acts by $r_0^n$. These statements prove
$\gamma_n(rz)=r^n\gamma_n(z)$, also at the coincident index $n=p=2$.

The only possibly nonzero products of positive divided powers, up to
interchanging their indices, are
\[
\begin{array}{c|c}
(i,j)&\gamma_i(z)\gamma_j(z)\\\hline
(1,1)&2\delta\epsilon uv\\
(1,p)&(\delta\chi^p+\epsilon\alpha^p)uv\\
(p,p)&2\alpha^p\chi^puv.
\end{array}
\]
Their required binomial coefficients reduce modulo $p$ to $2,1,2$.
For the other splits of a supported index, the binomial coefficient
is zero modulo $p$. To check this directly, take coefficients in
$(1+T)^p=1+T^p$, $(1+T)^{p+1}=(1+T^p)(1+T)$ and
$(1+T)^{2p}=(1+T^p)^2$. Splits of indices outside the support have
zero on both sides. This proves the product identity.

For composition, indices one are automatic. For $m,n\ge2$, the only
possibly nonzero iterate is
\[
 \gamma_2(\gamma_p(z))=\alpha^p\chi^puv=\gamma_{2p}(z).
\]
The required coefficient $(2p)!/(2!(p!)^2)$ is $1$ modulo $p$.
For odd $p$ this follows from $\binom{2p}{p}\equiv2\pmod p$;
for $p=2$ the integer coefficient is $3$. The reversed pair
$(m,n)=(p,2)$, when $p$ is odd, has coefficient
$(2p)!/(p!(2!)^p)$ divisible by $p$, and both sides vanish.
If $mn=p+1$, then $m,n<p$ and the numerator of
$(mn)!/(m!(n!)^m)$ contains a factor $p$ while its denominator does not.
There are no other supported products $mn$ with $m,n\ge2$.
Thus
\[
 \gamma_m(\gamma_n(z))=
 \frac{(mn)!}{m!(n!)^m}\gamma_{mn}(z)
\]
holds for every pair. All divided-power axioms have been checked.

A product of three positive divided powers is zero because $K^3=0$;
the product list shows that every nonzero product has total weight
at most $2p$. The divided powers are therefore nilpotent. Substituting
$x^2,y^2,xy$ in \eqref{eq-dieu-detector} proves the last assertions.
\end{proof}

\begin{remark}[The divided square]\label{rem-dieu-square}
At $p=2$, \eqref{eq-dieu-detector} reads in degree two
\[
 \gamma_2(z)=\alpha^2u+\chi^2v+\delta\epsilon uv.
\]
The mixed term is necessary: $\gamma_2(u+v)=uv$ while
$\gamma_2(u)=\gamma_2(v)=0$. The formula for the $p$-th operation in
Stacks \cite[Tag 07LJ]{Stacks} omits this term at $p=2$.
Lemma~\ref{lem-dieu-finite-detector} gives the corrected all-index
formula. The classical example's nonvanishing conclusion is unchanged.
\end{remark}

\section{A horizontal scalar on the reduced base}\label{sec-dieu-scalar}
This section constructs the morphism's coefficient and checks its three
required identities before interpreting it as a crystal morphism.

Set $P=\Z_p[a,b,c,d]$, $J=(p,ac,ad,bc,bd)$, and let
\[
 D=\widehat{D_P(J)}
\]
be the $p$-adic completion of the PD envelope relative to the canonical
PD structure on $(p)\subset\Z_p$. The hat denotes this completion.
Write $d:D\to\widehat\Omega^1_D$ for the PD derivation relative to
$\Z_p$. Its rule is $d\gamma_n(z)=\gamma_{n-1}(z)\,dz$.
The Frobenius lift of $P$ fixes $\Z_p$ and takes each polynomial
variable to its $p$-th power; let $\varphi$ be its extension to $D$.

\begin{proposition}[The scalar and its identities]\label{prop-dieu-scalar}
The element
\[
 \tau=\gamma_p(ac)\gamma_p(bd)-\gamma_p(ad)\gamma_p(bc)\in D
\]
is nonzero and satisfies
\[
 p\tau=0,\qquad d\tau=0,\qquad \varphi(\tau)=0.
\]
It consequently defines a nonzero element of
$H^0(\operatorname{Cris}(X/\Z_p),\OO_{\cris})$.
\end{proposition}

\begin{proof}
Put $A_1=\gamma_p(ac)\gamma_p(bd)$ and
$A_2=\gamma_p(ad)\gamma_p(bc)$. Applying PD homogeneity to the two
factorizations of $abcd$ gives
\[
 p! A_1=\gamma_p(abcd)=p! A_2.
\]
Since $(p-1)!$ is invertible in $\Z_p$, this gives $p\tau=0$.

For horizontality, the coefficient of $da$ in $d\tau$ is
\[
 \frac{a^{p-1}}{(p-1)!}
 \left(c^p\gamma_p(bd)-d^p\gamma_p(bc)\right)=0,
\]
since both terms in parentheses are $\gamma_p(bcd)$. The corresponding
identities with the variables permuted give zero for the other three
coefficients. These computations take place in the PD differential
module, so they prove $d\tau=0$ before and after completion.

For a PD element $z$, homogeneity gives
\[
 \gamma_p(z^p)=z^{p(p-1)}\gamma_p(z)
              =(p!)^{p-1}\gamma_p(z)^p.
\]
It follows that
\[
 \varphi(\tau)=(p!)^{2p-2}(A_1^p-A_2^p).
\]
The last difference is divisible by $A_1-A_2=\tau$, while its scalar
coefficient is divisible by $p$, including when $p=2$. Thus
$\varphi(\tau)=0$.

For nonvanishing, map $P$ to $B_p$ of
Lemma~\ref{lem-dieu-finite-detector} by
\[
 a\longmapsto x,\quad b\longmapsto y,\quad
 c\longmapsto x,\quad d\longmapsto y.
\]
Its image of $J$ lies in $K$ and its base map respects the divided
powers of $p$. The PD universal property gives a map from the
uncompleted envelope to $B_p$. Since $pB_p=0$, this map factors
through the reduction modulo $p$ and extends to its $p$-adic
completion. It takes $\tau$ to $uv\ne0$. Hence $\tau\ne0$ in $D$.

Finally the affine crystalline de Rham comparison
\cite[Proposition 60.21.3, Tag 07LG]{Stacks} identifies the kernel of
$d:D\to\widehat\Omega^1_D$ with the global crystalline scalars for
this polynomial presentation. This comparison does not require $D$
to be $p$-torsion free. Thus our horizontal nonzero element gives the
stated global section.
\end{proof}

\section{The two height-one groups}\label{sec-dieu-groups}
This section converts the scalar into a morphism and proves that it
cannot come from a group homomorphism.

\begin{lemma}[The constant crystals]\label{lem-dieu-constants}
In the ordinary contravariant convention, the two constant height-one
crystals on any $\F_p$-scheme are
\[
 \D(\mu_{p^\infty})=(\OO_{\cris},F=p,V=1),\qquad
 \D(\Q_p/\Z_p)=(\OO_{\cris},F=1,V=p).
\]
Multiplication by a global crystalline scalar $t$ is a morphism from
the first crystal to the second precisely when
$F_X^*(t)=pt$.
\end{lemma}
\begin{proof}
The functor is additive and compatible with base change; its
underlying crystal has rank equal to the height, in the standard
construction of Berthelot, Breen and Messing \cite{BBM} recalled in \cite[\S3]{Lau}. Over $\F_p$ a rank-one
crystal is a free rank-one $\Z_p$-module, by the affine connection
description \cite[Tag 07JH]{Stacks} applied to $\Z_p$.
On $\mu_{p^\infty}$ relative Frobenius is multiplication by $p$ and
Verschiebung is the identity. On the constant \'etale group these two
roles are reversed. Applying the contravariant functor and then base
change gives the displayed operators. The two morphism equations are
\[
 tF_{\mu}=F_{\rm et}F_X^*(t),\qquad
 F_X^*(t)V_{\mu}=V_{\rm et}t;
\]
both reduce to $pt=F_X^*(t)$.
\end{proof}

\begin{lemma}[The group Hom vanishes]\label{lem-dieu-no-group-map}
If $A$ is a reduced $\F_p$-algebra, then
\[\Hom_A(\Q_p/\Z_p,\mu_{p^\infty})=0.\]
\end{lemma}
\begin{proof}
A section $z$ of $\mu_{p^n}$ satisfies
$(z-1)^{p^n}=z^{p^n}-1=0$, hence $z=1$ by reducedness.
A morphism from the constant group scheme $\Z/p^n$ to $\mu_{p^n}$
is determined by the image of its standard generator, so it is zero.
The restrictions of a homomorphism of $p$-divisible groups to every
finite level are therefore zero, proving the assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-dieu-reduced}]
In the polynomial ring over $\F_p$ one has
\[
 (ac,ad,bc,bd)=(a,b)\cap(c,d).
\]
For example, a monomial in the intersection contains a variable from
each of the two pairs and is divisible by one of the four cross
products; membership follows monomial by monomial. The two ideals
on the right are prime. Their intersection is radical, so $R$ is
reduced. The finite presentation gives finite type.

By Proposition~\ref{prop-dieu-scalar} and
Lemma~\ref{lem-dieu-constants}, multiplication by $\tau$ is a nonzero
morphism $\eta$ in the indicated crystalline direction, with
$p\eta=0$. Lemma~\ref{lem-dieu-no-group-map} shows that no nonzero
group homomorphism can induce it. Thus the functor is not full.

Every polynomial in $R_I$ belongs to a polynomial ring in finitely
many variables over $R$, which is reduced; hence $R_I$ is reduced.
If $I$ is infinite, the ideal generated by all $t_i$ is not finitely
generated: any finite list of proposed generators uses only a finite
set $J$ of variables, and setting those variables to zero kills the
list but not $t_k$ for $k\in I\setminus J$. Thus $R_I$ is
nonnoetherian. Pull back $\eta$ along $\Spec R_I\to\Spec R$.
Evaluation at every $t_i=0$ provides a section of this map. If the pulled-back morphism were zero, pulling
it back along that section would make $\eta$ zero, a contradiction.
The operator identities persist under base change, and
Lemma~\ref{lem-dieu-no-group-map} again kills the group Hom.
\end{proof}

\begin{example}[The classical nonreduced base]\label{ex-dieu-classical}
For $R_0=\F_p[x,y]/(x,y)^2$, the classical scalar is
\[
 \tau_0=\gamma_p(x^2)\gamma_p(y^2)-\gamma_p(xy)^2.
\]
It gives the same nonfullness conclusion; see
Berthelot--Ogus \cite{BerthelotOgus}, \cite[Remark 3.4, p.~11 of arXiv:1811.09439v2]{Lau} and \cite[Tag 07LJ]{Stacks}.
To compare the formulas exactly, the substitution
$(a,b,c,d)=(x,y,x,y)$ induces a PD map of the corresponding completed
envelopes and sends $\tau$ to $\tau_0$. The identities in
Proposition~\ref{prop-dieu-scalar} descend along that map, and
Lemma~\ref{lem-dieu-finite-detector} detects $\tau_0$ as $uv$.
Here the group Hom vanishes for a different elementary reason:
every $p$-power root of unity belongs to $1+(x,y)$, a group killed by
$p$. A compatible system of roots $\zeta_n=\zeta_{n+1}^p$ is therefore
identically one. This recovers the constant-group form of the known
example with the correction at $p=2$ made explicit.
\end{example}

\section{Consequences and scope}
This section records the exact boundary of the counterexample.

\begin{corollary}[Adding the admissible Hodge filtration]
\label{cor-dieu-filtered}
The filtered crystalline Dieudonn\'e functor is not full over $X$ or
$\Spec R_I$, for any set $I$, either.
\end{corollary}
\begin{proof}
All these bases are reduced by Theorem~\ref{thm-dieu-reduced}. On a reduced
$\F_p$-scheme, forgetting the admissible filtration on a Dieudonn\'e
crystal is fully faithful \cite[Lemma 3.2, p.~10 of arXiv:1811.09439v2]{Lau}. Consequently the
extra morphism $\eta$ preserves that filtration. It still cannot come
from a group morphism, by Lemma~\ref{lem-dieu-no-group-map}.
\end{proof}

This corollary concerns the admissible Hodge filtration of ordinary
crystals, not the divided Frobenius operator of a divided Dieudonn\'e
crystal. The distinction matters: $p$-torsion makes division by $p$
nonunique. The present construction neither refutes a classification
using that extra operator nor supplies a criterion for fullness on
all reduced singular schemes. It answers the unrestricted ordinary
question negatively on an explicit reduced base, and identifies the
extra morphism completely.

\begin{remark}[Witt thickenings do not see the scalar]\label{rem-dieu-witt}
Zink \cite[Introduction, author's preprint p.~3]{Zink} explains in his
complete local display setting that the crystal recovers the data
$P,Q,F$, while recovering the divided operator $V^{-1}$ from
$pV^{-1}=F$ requires cancellation of $p$. His coefficient ring there
is the modified Witt ring $\widehat W(R)$. This observation does not
assert that evaluation on a single Witt thickening is faithful for
crystals on every reduced singular scheme.

Here the invisibility can be checked directly. For $n\geq1$, the
augmentation $W_n(R)\to R$ is a nilpotent thickening with the canonical
divided powers on its kernel; see \cite[\S1G, pp.~2212--2213]{LauRelations}
for the Witt divided powers and their compatibility with the base.
Lift $a,b,c,d$ to their Teichm\"uller representatives. Multiplicativity
gives $[a][c]=[ac]=0$, and likewise for the other three cross products.
The resulting PD maps $D\to W_n(R)$ therefore send each of the four
$p$-th divided powers in $\tau$ to zero. They are compatible as $n$
varies, so $\eta$ vanishes on the entire inverse system of Witt
thickenings. We make no assertion that these divided powers are
nilpotent in the stronger divided-power sense. Other PD thickenings
still detect $\eta$, by Lemma~\ref{lem-dieu-finite-detector}.
\end{remark}

\section*{Authorship and license}
GPT-6 Astra (OpenAI), ChatGPT Pro mode, wrote the construction, proofs, and polynomial and finite-Witt extensions. Claude Opus 5.5 (Anthropic) at effort max contributed the printed Nice reference, the initial Witt-thickening remark and the comparison with the complete-intersection theorem of de Jong and Messing. Gemini 4 Neon (Google) at extra high effort proofread the paper. No human has checked this paper. This paper is released under \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0 1.0 Universal}.

\begingroup\small\raggedright

\endgroup
\end{document}